\documentclass[12pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,margin=1.22in]{geometry}
\usepackage[hidelinks,pdfauthor={},pdftitle={Schemes of large planes on smooth hypersurfaces of fixed degree}]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\PP}{\mathbf P}
\newcommand{\AAf}{\mathbf A}
\newcommand{\FF}{\mathbf F}
\newcommand{\QQ}{\mathbf Q}
\newcommand{\ZZ}{\mathbf Z}
\newcommand{\OO}{\mathcal O}
\newcommand{\cS}{\mathcal S}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\mm}{\mathfrak m}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\numberwithin{equation}{section}
\title{Schemes of large planes on smooth hypersurfaces of fixed degree}
\author{}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Fix an integer $d\geq 3$. Over an infinite field, every projective scheme
$Z$ is the entire scheme of $(r-1)$-planes of a smooth degree-$d$ Fano
hypersurface for all sufficiently large $r$. One hypersurface realizes
$Z\times\Gr(m,r)$ simultaneously at all ranks $m\leq r$ with $m$ large
and $r-m\leq c m^{d-2}$. For this ruling the exponent is sharp. An
integral construction works over the affine space of lists of quadrics,
commutes with arbitrary base change, and admits smoothness at prescribed
finitely many characteristic-zero specializations. For degree $d$ in characteristic $p$ dividing $d-1$ a second construction gives a smooth family over
the entire coefficient space, including over the smallest finite fields.
Its ambient vector dimension is $2r+O_Z(1)$. A lift and
a rescaling give this dimension in characteristic zero for every
fixed degree at least three. The proofs use rank estimates
for restricted minors, generation of local ideals, and a bound for
rational coefficient vectors admitting geometric incidence witnesses.
\end{abstract}

\section{Introduction}

Let $Y\subset\PP^{N-1}_k$ be a hypersurface over a field $k$. Write
$F_{m-1}(Y)$ for its Fano scheme of projective $(m-1)$-planes. The
integer $m$ refers to vector rank throughout. Given an arbitrary projective
scheme $Z$ over $k$, we ask how much of the geometry of $Y$ can be fixed
in advance while requiring
\[
                         F_{r-1}(Y)\simeq Z .
\]
We impose no reducedness, irreducibility or dimension condition on $Z$.
In particular the isomorphism must recover every nilpotent thickening.

There are two independent parameters here, the degree of $Y$ and the
dimension of the planes. A construction in \cite[pp.~11--12]{Lines}
works over infinite fields with the plane dimension prescribed and the
degree allowed to grow. It also controls all smaller positive-dimensional
planes. We fix the degree instead. This changes both the geometry and
the available proof. A high-dimensional smooth cubic, for example, has
many lines. To prescribe the scheme of its largest planes we must allow
these smaller linear spaces, yet prevent them from assembling into
unwanted large ones.

\subsection{The main results}

Projective spaces parametrize lines in vector spaces. We write
$\Gr(m,V)$ for the Grassmannian of rank-$m$ subbundles of a vector
space $V$, with locally free quotient. We use $\Gr(m,r)$ when
$V=k^r$. The corresponding conventions apply over bases.

\begin{theorem}[Fixed degree]\label{thm:infinite}
Let $Z$ be a projective scheme over an infinite field $k$ and let
$d\geq3$. There is an embedding $Z\subset\PP^{n-1}_k$, a constant
$c>0$ and an integer $m_0$ with the following property. For each
sufficiently large $r$ there is a smooth degree-$d$ Fano hypersurface
\[
                   Y\subset\PP(k^n\otimes k^r)
\]
such that for all $m$ satisfying
\begin{equation}\label{eq:range}
          m_0\le m\le r,\qquad r-m\le c m^{d-2},
\end{equation}
there is an isomorphism
\begin{equation}\label{eq:scheme}
 Z\times\Gr(m,r)\ \xrightarrow{\ \sim\ }\ F_{m-1}(Y),
 \qquad ([u],A)\longmapsto u\otimes A .
\end{equation}
In particular $F_{r-1}(Y)\simeq Z$ and the universal family of these
planes evaluates by the Segre embedding of $Z\times\PP^{r-1}$.
\end{theorem}

In this theorem $u\otimes A$ denotes the product of a line with a
subspace. If $\cS_m$ is the tautological bundle on $\Gr(m,r)$, the
tautological bundle of the target in \eqref{eq:scheme} pulls back to
$\OO_Z(-1)\boxtimes\cS_m$. The Pl\"ucker bundle thus pulls back to
$\OO_Z(m)\boxtimes\det(\cS_m^\vee)$.
When $Z$ is nonempty and $r\geq 2$, the exhibited $r$-spaces have
maximum dimension among all linear spaces on $Y_{\bar k}$. Indeed all
rank-$r$ hyperplanes in a putative rank-$(r+1)$ space would occur in
\eqref{eq:scheme}. Any two distinct ones intersect nontrivially,
whereas two different spaces $u\otimes k^r$ intersect only at zero.
For $Z=\varnothing$ the assertion simply excludes spaces of the indicated
ranks.

The interval has a geometric explanation. One possible unwanted plane
intersects a required plane in a hyperplane. The price of excluding this
configuration governs the lower end of the interval. We show in
Proposition~\ref{prop:obstruction} that if $Z$ is geometrically
nonempty, $m\geq 2$, and an outside point of $Y$ exists, the prescribed
description forces
\begin{equation}\label{eq:necessary}
                  r-m\leq \binom{m+d-3}{d-2}-2 .
\end{equation}
Here an outside point means a geometric point outside one of the
prescribed $r$-spaces. This condition is automatic in
Theorem~\ref{thm:infinite}. Consequently the power of $m$ in
\eqref{eq:range} is optimal for this configuration. We do not claim an
optimal constant or an obstruction to other embeddings of the parameter
scheme.

The same method gives an integral statement. For $n\geq3$ and $b\geq0$,
let $B_{n,b}$ be the affine space over $\ZZ$ parametrizing ordered lists
of $b$ homogeneous quadrics in $n$ variables. Denote their common zero
scheme in $\PP^{n-1}_{B_{n,b}}$ by $\cZ$.

\begin{theorem}[Integral family]\label{thm:integral}
Fix $n,b,d$ as above. There are $c>0$ and $m_0$ such that for every
sufficiently large $r$ a single homogeneous degree-$d$ polynomial $f$
in $nr$ variables, with coefficients affine-linear over $\ZZ$ in the
coordinates of $B_{n,b}$, defines a flat projective hypersurface family
$Y$ over $B_{n,b}$ satisfying
\[
 F_{m-1}(Y/B_{n,b})=\cZ\times_{B_{n,b}}\Gr_{B_{n,b}}(m,r)
\]
via the ruling in \eqref{eq:scheme}, for every $m$ in
\eqref{eq:range}. The identities hold after arbitrary base change.
One may prescribe any finite list of geometric points of $B_{n,b}$
in characteristic zero and require smooth Fano fibers at all of them.
\end{theorem}

The smoothness assertion concerns a finite list chosen before $f$.
The theorem gives exact plane schemes even in fibers where the
hypersurface may be singular. The construction also gives a smooth
solution over sufficiently large finite fields for fixed $n,b,d,r$.
The small-field smooth result below uses a different equation.

\begin{theorem}[A smooth family in positive characteristic]
\label{thm:frob}
Let $P\ge2$ and let $p$ be a prime divisor of $P$. Fix the number of variables
and the length of a list of quadrics. On the affine coefficient space
$B$ of such lists over $\FF_p$, let $\cZ\to B$ be the projective family
they define. There is a constant $b_0$ such that for every sufficiently
large $r$ there is a smooth family of degree-$(P+1)$ Fano hypersurfaces
\[
            X\subset\PP^{2r+b_0-1}_B,\qquad
            F_{r-1}(X/B)\simeq\cZ .
\]
The equation has coefficients affine-linear in the parameters. The
isomorphism is compatible with arbitrary base change.
\end{theorem}

In particular smooth cubics work over $\FF_2$, and smooth quartics over
$\FF_3$. The coefficient family here is defined over the prime field,
even for use over a much larger field. Its ambient dimension approaches
a necessary bound. If a smooth hypersurface of degree at least two in
$\PP^{N-1}$ contains an $(r-1)$-plane, then $2r\le N$. For degree at least
three, equality forces the entire scheme of such planes to be finite
\'etale. We recall both arguments in Section~\ref{sec:limits}.
The lifting argument in Section~\ref{sec:lift} then gives
the same dimension $2r+O_Z(1)$ in characteristic zero for
\emph{every} fixed degree at least three. For this conclusion
we prescribe the top rank alone.

\subsection{Position among earlier results}

For a general hypersurface of degree $d$, the parameter count for the
scheme of rank-$m$ planes gives
\begin{equation}\label{eq:expected}
                   m(N-m)-\binom{m+d-1}{d}.
\end{equation}
See Debarre and Manivel \cite{DM} for the geometry of Fano schemes of
complete intersections, and \cite{CZ,BCFS} for further results in
the general and very general cases. Beheshti and Riedl \cite{BR}
give bounds ensuring the expected behavior for arbitrary smooth
complex hypersurfaces in large ambient dimension relative to the plane
dimension. In both of our main constructions $N$ is linear in $r$.
For $m=r$ the expression \eqref{eq:expected} tends to minus infinity.
Indeed, restriction of forms to a fixed plane is surjective, so a
general form in this range has no such plane. We construct special
members of the smooth locus.

There is also a distinction between the existence of a plane and
prescribing the entire parameter scheme. For rational linear spaces
over finite fields see \cite{FinitePlanes,DLR}. For hypersurfaces in
characteristic $p$ whose monomials are products of a $p^e$-th power
and a linear form, Cheng \cite{Cheng} develops the geometry of their
Fano schemes using the underlying forms. Our positive-characteristic
construction uses some of these monomials, together with other mixed
terms that control the additional planes. The finite-field Bertini
theorems of Poonen \cite{Poonen} and Wutz \cite{Wutz} give important
ways of producing smooth sections as degree grows. Here the degree
is held fixed throughout each construction.

The problem also fits into the study of arbitrarily bad singularities
of moduli spaces \cite{Vakil} and exact geometric realizations in
Grassmannians, such as the quiver construction of Reineke
\cite{Reineke}. The result of \cite{Lines} already realizes arbitrary
projective schemes, including their nonreduced structures, on smooth
hypersurfaces. Its proof preserves the scheme of lines on an auxiliary
variety. The fixed-degree problem addressed here calls for estimates
on the restrictions to large subspaces, including subspaces that differ
from the prescribed ones by a single direction.

\subsection{Method}

In the first construction we choose an equation in the ideal of a
Segre family. For an unwanted $m$-plane meeting a ruling space in rank
$m-t$, the restricted minors alone provide order $mt$ independent
quadrics. After multiplication by arbitrary forms of degree $d-2$,
the number of independent conditions has order at least $m^{d-1}t$.
The space of possible witnesses has dimension bounded in terms of
$m(r-m)+rt$. In particular, keeping track of $t$ is essential.

At a prescribed point, the same kind of estimate applies to functionals
on $J/\mm J$, where $J$ is the ideal we want to generate in a local
ring with maximal ideal $\mm$. This tests every generator, including
generators of order greater than one. For the integral result we
exclude even formal assignments of values to a list of generators,
without imposing syzygies. This stronger test can be checked in
residue fields and still implies equality over the total base.

For a finite coefficient field we must exclude geometric witnesses
defined over extensions of unbounded degree. Section~\ref{sec:count}
gives an incidence estimate using two projective factors. Its
dependence on the number of parameters is important for retaining
the full range \eqref{eq:range}. An integral avoidance argument then
chooses one tuple over $\ZZ$.

For Theorem~\ref{thm:frob} we introduce a large common vector space
in the desired planes, and a second block of coordinates dual to
its role in the equation. A triangular condition on the derivatives
forces smoothness, independently of all free coefficients. A
deterministic rank argument handles planes with small projection
to the second block. The remaining planes allow a cubic number of
independent restrictions in the size of that block, so the finite-field
estimate applies. A final local calculation deals separately with
the coincident monomials in degree three.

\section{Plane schemes and the prescribed family}
\label{sec:ruling}

\subsection{The equations of a plane scheme}

Let $E$ be a vector bundle on a scheme $S$, and let $f$ be a
homogeneous form of degree $d$ on $E$. A subbundle $L\subset E_T$
of rank $m$ over a test scheme $T\to S$ gives a $T$-point of
$F_{m-1}(V(f)/S)$ if the restriction of $f$ to $L$ vanishes as a
section of $\Sym^d L^\vee$. Thus the plane scheme is the zero
scheme of the restricted section on $\Gr_S(m,E)$. It commutes with
arbitrary base change. In a Grassmann chart one substitutes a matrix
of linear forms in $m$ variables and takes all coefficients of the
result. Equality of functions on the set of points of a finite field
would give a different test.

For a closed immersion $Z\subset\PP^{n-1}$ defined by homogeneous
equations of various degrees, it will be convenient to arrange that
the equations are quadratic. Here and below an assertion that equations
define a projective scheme is an assertion about its ideal sheaf.

\begin{lemma}\label{lem:veronese}
Every projective scheme over a field or over $\ZZ$ has an embedding
defined by a finite list of homogeneous quadrics. One may increase
the number of variables arbitrarily.
\end{lemma}
\begin{proof}
Start with a projective embedding and a finite set of homogeneous
generators. Take a Veronese embedding of degree $a\ge1$ at least the
maximum of their degrees. Products of two degree-$a$ monomials give
every monomial of degree $2a$. Hence all multiples of each generator
up to degree $2a$, homogeneous of that degree, lift to quadrics on the
new projective space. On each standard chart the multiple by a power
of the chart coordinate recovers the original equation up to a unit.

For completeness, the Veronese ideal itself is generated by quadratic
exchanges. A monomial in the new variables gives a list of blocks of
$a$ letters. Exchanging a letter between two blocks preserves the
image monomial. Such exchanges connect every pair of block divisions
of the same multiset, by first arranging one block, then the next.
The kernel is generated additively by differences of monomials with
the same image, since distinct image monomials are linearly independent
over the base. This proves the assertion also over $\ZZ$. To add a
zero coordinate include its products with all coordinates, including
itself.
\end{proof}

\subsection{The ruling inside the Grassmannian}

Let $U$ and $V$ be free of ranks $n$ and $r$. We write the coordinates
of $U\otimes V$ as the entries $x_{ia}$ of a matrix with $n$ rows.
To a line $[u]\subset U$ associate $L_u=u\otimes V$. The morphism
\begin{equation}\label{eq:ruling}
 \iota_m: \PP(U)\times\Gr(m,V)\longrightarrow\Gr(m,U\otimes V),
 \qquad ([u],A)\longmapsto u\otimes A
\end{equation}
is a closed immersion. Indeed, choose $m$ columns in a single row
as pivot coordinates on a Grassmann chart. Its inverse image is
the product of the chart on which that row coordinate of $u$
is nonzero and the chart of $A$ given by those columns. Normalize
the pivot coordinate of $u$ to one. Write the pivot row as $Bv$,
where $v$ is a column of $m$ variables and $B$ is an $r$-by-$m$
matrix with one identity block. All other rows are $T_i v$ with
\[
                          T_i=\lambda_i B .
\]
These identities cut out the image in the chart, because $\lambda_i$
is recovered at any fixed diagonal position of the identity block.
The charts cover the source. The map is proper, so the image is
closed in the whole target, proving the claim.

Let $q_1,\ldots,q_b$ be the chosen quadrics in the row variables $u$.
For each fix an ordered expression
$q_j=\sum_{i,l}q_{jil}u_i u_l$, using, for example, only $i\le l$.
The list $\cQ$ of quadrics on $U\otimes V$ has two parts.
\begin{enumerate}
\item all $2$-by-$2$ minors of the matrix $x$,
\item for every $j$ and ordered column pair $a,a'$ the form
\[
                       \sum_{i,l} q_{jil}x_{ia}x_{la'}.
\]
\end{enumerate}
We retain the list with its indices even if some entries specialize
to zero. Its common zero scheme in projective space is
$Z\times\PP(V)$ under the Segre embedding. To verify this, use a
nonzero matrix entry as pivot. The minors through that entry express
the complementary block in terms of the pivot row and column. The
other equations become $q_j(u)v_a v_{a'}$ on rank-one matrices,
and some $v_a$ is a unit in the chosen coordinates.

Now form the linear system
\begin{equation}\label{eq:linear}
          f=\sum_{Q\in\cQ} QH_Q,\qquad
          H_Q\in\Sym^{d-2}(U\otimes V)^\vee .
\end{equation}
The coefficient space is the affine space of all tuples $(H_Q)$.
We do not quotient out its linear redundancies. Keeping this space
independent of the coefficients of $q_j$ makes \eqref{eq:linear}
affine-linear in the list of input quadrics when the tuple is fixed.
For every tuple, the right hand side restricts identically to zero on
the family \eqref{eq:ruling} over $Z$.

\section{How many equations does a moving plane impose?}

All linear algebra in this section may be carried out over an
algebraically closed field of arbitrary characteristic. We use
polar values of a quadratic map $q$, namely
$q(v+w)-q(v)-q(w)$. No division by two is involved.

\begin{lemma}[Multiplying quadrics]\label{lem:multiply}
Suppose a space of quadratic forms in $m$ variables has dimension
$\beta$. The span of its products with all forms of degree $d-2$
has dimension at least
\begin{equation}\label{eq:products}
              \beta\binom{m+d-3}{d-2}\big/\binom d2 .
\end{equation}
\end{lemma}
\begin{proof}
Choose a basis with distinct leading monomials for a fixed monomial
order. Multiplication by a monomial of degree $d-2$ multiplies each
leading monomial by that monomial. A monomial of degree $d$ has at
most $\binom d2$ quadratic monomial divisors, by choosing two letters
of a word representing it. Keep one product for each different leading
monomial.
\end{proof}

\subsection{A wedge estimate}

Let $A\subset V$ have dimension $a\ge8$. For a linear map $T:A\to V$
put
\[
          \rho(T)=\min_{\lambda}\rank(T-\lambda\,\mathrm{incl}).
\]
The quantity $\rho(T)$ measures how many directions one must discard
before $T$ can act as a scalar.

\begin{lemma}\label{lem:wedge}
The coordinate quadrics of $v\mapsto v\wedge Tv$ on $A$ span a
space of dimension at least $a\rho(T)/16$.
\end{lemma}
\begin{proof}
Choose a maximal list of pairs $v_i,Tv_i$ such that the combined list
of vectors is linearly independent. Say there are $l$ pairs. In the
quotient of $V$ by their span the vectors $v$ and $Tv$ have dependent
images for every $v\in A$. If the image of $A$ has dimension at least
two, then the maps to the quotient induced by inclusion and by $T$
are proportional. In fact, comparing two independent images and their
sum gives the same proportionality constant. Any other nonzero image
is independent of at least one of the two. Adding an element of the
kernel of the first map to each of the two chosen vectors shows that
its image under the second map must lie in both independent lines.
Thus $\rho(T)\le 2l$. If the image of $A$ has dimension at most
one, then $a\le 2l+1$.

In either case retain $l'=\min(l,\lfloor a/4\rfloor)$ of the pairs,
so that $l'\ge \rho(T)/8$. Let $D$ be their $2l'$-dimensional span,
and choose $a-2l'$ vectors $w_j$ of $A$ independent modulo $D$.
The polar values
\[
                  v_i\wedge Tw_j+w_j\wedge Tv_i
\]
are independent. Indeed, pass to
$(D\wedge V)/\bigwedge^2 D\simeq D\otimes(V/D)$, then project the
first factor onto the span of the $Tv_i$ along the span of the $v_i$.
The images are $-Tv_i\otimes\bar w_j$. Every polar value belongs to
the span of values of the quadratic map. Its dimension is bounded
above by the dimension of the span of the coordinate quadrics, by
duality. Since $l'(a-2l')\ge a\rho(T)/16$, this proves the lemma.
\end{proof}

Another useful elementary count is
\begin{equation}\label{eq:wedge}
 \dim(A\wedge D)=a b'-\binom{l+1}{2}\ge ab'/4,\qquad
 b'=\dim D,\quad l=\dim(A\cap D),\quad a\ge2.
\end{equation}
Extend a basis of $A\cap D$ to bases of both spaces. Among the
$a b'$ ordered products the only losses are the diagonal zeros and
the repeated products inside the intersection. For $l\ge2$ use
$l(l+1)/2\le3l^2/4$ and $l^2\le ab'$. For $l=1$ use $ab'\ge2$.

\subsection{Distance to the ruling}

For an $m$-space $L\subset U\otimes V$ put
\[
                  t=m-\max_{[u]\in\PP(U)}\dim(L\cap L_u).
\]
In particular $t=0$ means that $L$ has a fixed left factor.

\begin{lemma}\label{lem:minor}
If $m\ge8n$ and $t\ge1$, the restrictions of the minors to $L$
span a space of quadrics of dimension at least $mt/(64n^2)$.
\end{lemma}
\begin{proof}
Choose a row of maximum rank $a$ on $L$ and call it the first row.
Since all rows together recover a vector of $L$, we have $a\ge m/n$.
Let $A\subset V$ be the first row image and set $s=m-a$.

If $s\ge t/2$, another row has rank $b'\ge s/(n-1)$ on the kernel
of the first. Write $D$ for this latter image. Polarizing the minors
of these two rows with one argument in the first kernel gives all
products in $A\wedge D$. Equation~\eqref{eq:wedge} gives at least
$mt/(8n(n-1))$ independent quadrics.

If $s<t/2$, choose a complement of the kernel and identify it with
$A$. The other rows on this complement are maps $T_i:A\to V$.
For each $i$ choose a minimizing scalar $\lambda_i$. On the common
kernel of $T_i-\lambda_i\,\mathrm{incl}$ the corresponding matrix
has fixed left factor $(1,\lambda_2,\ldots,\lambda_n)$. Hence
\[
           m-t\ \ge\ a-\sum_{i=2}^n\rho(T_i).
\]
It follows that some $\rho(T_i)\ge t/(2(n-1))$. Apply
Lemma~\ref{lem:wedge} using $a>m/2$ to obtain the claimed bound.
\end{proof}

Apply these estimates to the map from the tuple
$(H_Q)$ to $f|_L$. Restriction of a homogeneous form on $U\otimes V$
to $L$ is surjective in every degree. For $t\ge1$ the rank of the
map is therefore at least
\begin{equation}\label{eq:rank}
             \kappa m^{d-1} t,\qquad
 \kappa=\frac{1}{64n^2\binom d2(d-2)!}.
\end{equation}
If $t=0$, write $L=u\otimes A$. When $[u]\notin Z$ one of the
quadrics $q_j(u)$ is nonzero. All products of two coordinate functions
of $A$ occur up to this common scalar, so the rank is then
$\binom{m+d-1}{d}$.

\section{Generating the local ideal}

Fix $m$ and a geometric point of the prescribed family in the chart
of \eqref{eq:ruling}. Label the pivot row by 1 and move the pivot
columns to the first $m$ positions. In the Grassmann chart all
subspaces are represented by the graph
\begin{equation}\label{eq:graph}
 v\longmapsto (Bv,T_2v,\ldots,T_nv),\qquad
 B=\begin{pmatrix}I_m\\ B'\end{pmatrix}.
\end{equation}
Put $\lambda_i=(T_i)_{11}$, $D_i=T_i-\lambda_i B$, and
$\lambda=(1,\lambda_2,\ldots,\lambda_n)$. In the local ring of
the chart the ideal $J$ of our prescribed family has generators
\begin{equation}\label{eq:generators}
             (D_i)_{a l},\qquad q_j(\lambda).
\end{equation}
This description holds over arbitrary coefficient bases. Write $J_f$
for the ideal generated by the coefficients of the restriction of $f$.
We have $J_f\subseteq J$.

\subsection{Testing generators in the residue field}

At a point of the family, with ambient local maximal ideal $\mm$,
equality of the ideals is equivalent by Nakayama's lemma to surjectivity
of $J_f\to J/\mm J$. This tests more than tangent spaces. For example
$(x^2)$ and $(x^3)$ at zero give the same tangent space, but $x^2$
has nonzero class in $(x^2)/\mm(x^2)$.

Suppose equality fails. After extension of the residue field to an
algebraic closure, choose a nonzero functional on $J/\mm J$ vanishing
on $J_f$. Write $A_i$ for its values on the entries of $D_i$, so
$(A_i)_{11}=0$, and write $a_j$ for its values on $q_j(\lambda)$.
The matrices and scalars are not all zero. We can test these assignments
without knowing the relations among the generators.

Indeed, let $B_0$ and $u$ be the residue values of $B$ and $\lambda$.
Put $w=B_0v$ and $A_1=0$. For each $Q\in\cQ$ take the value of the
functional on every coefficient of the restricted $Q$, obtaining a
quadratic $Q^*(v)$. For a minor between rows $i,l$, the answers are
the corresponding coordinates of
\begin{equation}\label{eq:starminor}
                  u_i w\wedge A_l v+u_l A_i v\wedge w.
\end{equation}
For a lift of $q_j$ in columns $a,a'$ the answer is
\begin{align}
 Q^*(v)={}&a_j w_a w_{a'} \notag\\
     &+\sum_{i,l}q_{jil}
       \big( u_i w_a(A_l v)_{a'}+
                     u_l(A_i v)_a w_{a'}\big),\label{eq:starq}
\end{align}
where $q_{jil}$ in the second line are residue values. These formulas
follow by substitution of $\lambda_i B+D_i$ and omission of products
of two elements of $J$. Every coefficient of a restricted $Q$ belongs
to $J$. Consequently the vanishing on $J_f$ gives the identity
\begin{equation}\label{eq:stareq}
                \sum_{Q\in\cQ}Q^*(v)\, H_Q(u\otimes B_0v)=0.
\end{equation}
For the estimates we allow \emph{all} assignments of the $A_i,a_j$
of the indicated form, whether or not they come from functionals.
This keeps \eqref{eq:stareq} polynomial in parameters even at points
where the number of minimal generators jumps.

\begin{lemma}\label{lem:functional}
If every $A_i$ is zero and some $a_j$ is nonzero, the rank of the
conditions \eqref{eq:stareq} on $(H_Q)$ is $\binom{m+d-1}{d}$.
Otherwise, for a nonzero assignment with some $A_i\ne0$, put
\[
                   t=\max_{i\ge2}\min_\mu\rank(A_i-\mu B_0).
\]
Then $1\le t\le m$ and, for $m\ge8n$, the rank is at least
$\kappa m^{d-1}t$.
\end{lemma}
\begin{proof}
In the first case \eqref{eq:starq} gives all quadratic monomials
on the first $m$ coordinates. In the second case the first-entry
normalization excludes any nonzero scalar multiple of $B_0$. Identify
$k^m$ with the image of $B_0$. The minors between the pivot row
and a maximizing row give the coordinates of $B_0v\wedge A_i v$.
Apply Lemmas~\ref{lem:wedge} and \ref{lem:multiply}.
\end{proof}

This argument applies at a point of a scheme over $\ZZ$. For example
a generator divisible by the residue characteristic can give a nonzero
class in $J/\mm J$, even though its equation on the fiber vanishes.
Allowing independent formal values $a_j$ ensures this possibility is
included.

\subsection{Parameter spaces for all tests}

We summarize the cost of describing a potential failure. Permit the
quadrics $q_j$ themselves to vary, with $D=b\binom{n+1}{2}$ coefficients.
The parameter counts below include these $D$ variables. They do not
include the unknown tuple $(H_Q)$. For each test, in each indicated
chart, failure entails a linear system on that tuple with polynomial
entries of degree bounded solely in terms of $n,b,d$. Here $m\ge8n$.

\begin{enumerate}
\item For a plane with discrepancy $t\ge1$ choose $[u]$ attaining
the maximum, an $(m-t)$-space in $V$, and $t$ additional vectors in
$U\otimes V$. Form a frame with its first $m-t$ entries in $L_u$.
Using projective and Grassmann charts, this takes at most
\begin{equation}\label{eq:param1}
                 D+n-1+(m-t)(r-m+t)+nrt
\end{equation}
parameters, with at most $n\binom{r}{m-t}$ charts. The frame entries
have degree at most two. The rank is bounded below by
\eqref{eq:rank}.

\item For a nonzero assignment with some $A_i\ne0$, choose $[u]$,
a matrix $B_0$ as in \eqref{eq:graph}, the $a_j$, and write
$A_i=\mu_i B_0+E_i G_i$ with factors of sizes $r$ by $t$ and
$t$ by $m$. Every matrix of rank at most $t$ admits such a
factorization, using zero columns if necessary. The count is at most
\begin{equation}\label{eq:param2}
       D+n-1+m(r-m)+b+(n-1)(1+rt+tm),
\end{equation}
with at most $n\binom rm$ charts. Lemma~\ref{lem:functional} gives
the same rank bound.

\item For the two tests with full rank $\binom{m+d-1}{d}$, namely an
unwanted $u\otimes A$ and an assignment with all $A_i=0$, at most
\[
                   D+n-1+m(r-m)+b
\]
parameters and $2n\binom rm$ charts suffice.
\end{enumerate}

The polynomial degree bound follows by substituting the
parametrizations into a fixed degree product. The number of summands
may grow with $r$ but the degree of each summand is bounded. For
each test we can enlarge the incidence to all witnesses in the
chart for which the coefficient matrix has at least the asserted
rank. This removes any need to describe the condition of attaining
the maximum in the definition of discrepancy.

\section{Incidence bounds over a finite grid}\label{sec:count}

A finite-field existence argument must avoid planes over the algebraic
closure and must do so with a single tuple of coefficients over the
ground field. We prove a bound that depends on the rank of the
conditions and the number of parameters, with no loss in the exponent
from the number of unknown coefficients.

\begin{lemma}[Geometric witnesses]\label{lem:count}
Let $K$ be algebraically closed, $S\subset K$ a finite set of
cardinality $q$, and $M(y)$ a matrix with $N$ columns and entries of
degree at most $C\ge1$ in $l$ variables. For $1\le R\le N$ let
\[
 \mathcal B=\{z\in K^N: \ \exists y\in K^l,\quad
               M(y)z=0,\quad \rank M(y)\ge R\}.
\]
Its closure has dimension at most $N-R+l$. If $l<R$, then
\begin{equation}\label{eq:count}
 |\mathcal B\cap S^N|
 \ \le\ (l+1)\max_{0\le i\le l}
       \left\{\binom Ri C^i\right\} q^{N-R+l}.
\end{equation}
\end{lemma}

\begin{proof}
The dimension estimate follows by taking fibers over the witness $y$.
For the second assertion we give the degree argument in detail.

Choose $l+1$ constant matrices $D_j$ compressing the rows of $M$
to $R$ rows. They can be chosen so that for every $y$ of rank at
least $R$, some $D_j M(y)$ has rank $R$. For a fixed such $y$,
failure for one $D_j$ is a proper closed condition, as a suitable
choice of rows works. In the product of the matrix spaces the
simultaneous failures have codimension at least $l+1$. Varying $y$
adds at most $l$ dimensions. Thus the closure of the projection of
this incidence is proper. This argument only needs an infinite field
of definition for the compressions. In particular they may be taken
over $K$ regardless of $S$.

Fix one compression and let $\Omega\subset\AAf^l$ be its open
rank-$R$ locus. Skip this compression if $\Omega$ is empty.
Homogenize the entries in the $y$ variables to degree $C$, and
homogenize $z$ to $[z_0:z_1:\cdots:z_N]$ by a new coordinate $z_0$.
The $R$ equations of the compressed system have bidegree $(C,1)$ in
$\PP^l\times\PP^N$. Over $\Omega$ their common locus is a projective
bundle with fiber $\PP^{N-R}$. Its closure $W$ is irreducible, of
dimension $L=l+N-R$. Denote the image under the second projection
by $X$, of dimension $e\le L$. The projection is proper.

Let $H_1,H_2$ be the two hyperplane classes. The number
\[
                \int_W H_1^{L-e}H_2^e
\]
is at least $\deg X$. Indeed a general complementary linear section
of $X$ consists of $\deg X$ geometric points and can be taken where
the fibers have dimension $L-e$. Each nonempty such fiber in
$\PP^l$ contributes at least one after cutting by $L-e$ general
hyperplanes. This lower bound does not require separability of the
projection.

We also have the multihomogeneous B\'ezout bound
\begin{equation}\label{eq:bidegree}
 \int_W H_1^{L-e}H_2^e
 \ \le\
 [H_1^l H_2^N](CH_1+H_2)^R H_1^{L-e}H_2^e
   =\binom{R}{i} C^i,\qquad i=l-(L-e).
\end{equation}
Here $0\le L-e\le l$. To justify the inequality, take the equations
in order and retain after each step the closure of the locus over
$\Omega$. Each partial system has independent rows there, so its
closure is irreducible of the expected dimension. The next divisor
meets it properly and contains the next closure with multiplicity at
least one. Discarding components over the boundary can only decrease
the remaining intersections with globally generated divisor classes.
This gives \eqref{eq:bidegree} by the product formula in the Chow ring
of two projective spaces, with $H_1^{l+1}=H_2^{N+1}=0$ and
$\int H_1^l H_2^N=1$. See \cite[Chapters~2--3]{Fulton}. In particular,
possible extra components at infinity are harmless.

An affine variety of dimension at most $e$ and sum of component
degrees $\Delta$ has at most $\Delta q^e$ points in the grid $S^N$.
For each positive-dimensional irreducible component take a
nonconstant coordinate and intersect with each of its $q$ possible
values. Each slice has smaller dimension and total degree at most
the original degree, by the hyperplane section bound. Induction
from dimension zero proves the claim. See also \cite{LR} for
finite-field point bounds. Applying this to $X$ in the chart
$z_0=1$ and summing over the compressions proves \eqref{eq:count}.
\end{proof}

\begin{remark}\label{rem:ratio}
For any fixed $C$ there is $\eta>0$ such that whenever $l\le\eta R$
and $R$ is sufficiently large, the fraction of bad tuples in $S^N$ is
at most $q^{-R/2}$ for every $q\ge2$. To see this, take
$\eta<1/4$ so small that
$\eta\log(\mathrm e C/\eta)<(\log 2)/8$. For $1\le i\le l$ use
$\binom Ri\le(\mathrm e R/i)^i$ and monotonicity of
$x\log(\mathrm e C/x)$ on $(0,1)$. The maximum in \eqref{eq:count}
is at most $2^{R/8}$, and $l+1\le 2^{R/8}$ for large $R$. If the
equations are affine-linear in the unknowns, add one constant column
and set its variable to 1. For $S=\FF_q$ this costs at most a factor
$q$ in the fraction, because the slice contains $q^{N-1}$ points.
\end{remark}

\section{Simultaneous avoidance and smoothness}
\label{sec:avoid}

Let $n,b,d$ be fixed. In all the tests of Section~4, including the
quadratic inputs among the witness parameters, a common polynomial
degree bound $C$ can be used. Choose $\eta$ as in
Remark~\ref{rem:ratio}.

\begin{proposition}\label{prop:avoid}
There are constants $c>0,m_0$ such that for all sufficiently large
$r$ the following holds. The union of the bad sets for the tests
of Section~4 over all $m$ in \eqref{eq:range} has closure of
codimension at least two in the space of tuples $(H_Q)$ over every
algebraically closed field. Over every finite field, the fraction of
ground-field tuples failing any of these tests over the algebraic
closure tends to zero as $r\to\infty$, uniformly in the field.
\end{proposition}
\begin{proof}
For $t\ge1$ the parameter counts \eqref{eq:param1} and
\eqref{eq:param2} satisfy
\[
        l\le K\big(1+m(r-m)+rt\big)
\]
for $K$ depending only on $n,b$. Use
$R=\lfloor\kappa m^{d-1}t\rfloor$. For large $m$ we have
\[
 \frac lR\le
 \frac{2K}{\kappa}\left(
      \frac1{m^{d-1}}+\frac{r-m}{m^{d-2}t}
                    +\frac{r}{m^{d-1}}\right).
\]
Under \eqref{eq:range} the last two terms are bounded respectively
by $c$ and $m^{2-d}+c/m$. Choose $c>0$ sufficiently small, then
$m_0\ge8n$ sufficiently large to have $l\le\eta R$. The tests of
full rank have $l\le K(1+m(r-m))$ and
$R=\binom{m+d-1}{d}\ge m^d/d!$, so the same conclusion holds after
increasing $m_0$. The dimension assertion of Lemma~\ref{lem:count}
now gives codimension at least two for every bad image closure.

There are at most a constant times $r^2 2^r$ tests, counting all
charts, all $t$ and all $m$. Their ranks are bounded below by a
constant times $m^{d-1}$. Uniformly for the admissible ranks,
\[
           r\le m+c m^{d-2}\le(1+c)m^{d-2}.
\]
In particular the least admissible $m$ tends to infinity, and the
least rank bound divided by $r$ tends to infinity. The sum of the
probabilities from Remark~\ref{rem:ratio} therefore tends to zero
even for $q=2$.
\end{proof}

Avoidance of these tests has the following precise meaning. After
choosing the tuple, allow arbitrary values of the input quadrics.
All geometric planes of each tested rank lie on the prescribed
ruling over the zero scheme. On this ruling the ideal of the plane
scheme is the full ideal \eqref{eq:generators}, by the calculation
of Section~4. If the coefficients vary over a base, the same reasoning
applies whenever the tests are avoided over algebraic closures of all
residue fields. Indeed the formal assignments already account for
the coefficient directions in every local ring of the relative
Grassmannian. For a tuple over a field it suffices to check emptiness
over one algebraic closure, since each bad incidence is constructible
of finite type. Existence over any extension would imply existence
over that algebraic closure.

\subsection{The smooth locus}

We next fix the input quadrics. Write $N_0=nr$ for the number of
ambient variables. Outside $Z\times\PP(V)$ some $Q$ is nonzero.
The first jets of its multiples $QH_Q$ span the entire space of
first jets at the point. In an affine chart the forms $H_Q$ yield
a constant and all linear coordinates since $d-2\ge1$.
Multiplication by a local unit induces an invertible map on first
jets. Thus singularity at this prescribed point imposes $N_0$
linear conditions including the value of the equation. The point
has at most $N_0-1$ parameters. This argument applies even when the
characteristic divides $d$.

At a geometric point of $Z\times\PP(V)$ the conormals of the minors
generate the conormal space of the ambient Segre variety. Its
dimension is $(n-1)(r-1)$, as one sees using the minors through
a nonzero pivot entry. The evaluations $H_Q$ there can be prescribed
independently. Thus singularity on the base locus imposes at least
$(n-1)(r-1)$ conditions. There are at most $n+r-2$ parameters for
the point, and
\[
                         (n-1)(r-1)>n+r-2
\]
for $n\ge3$ and large $r$. Singularity anywhere therefore lies in a
proper closed subset of coefficient space, using projectivity of
the singular incidence.

\begin{proof}[Proof of Theorem~\ref{thm:infinite}]
Use Lemma~\ref{lem:veronese} and enlarge $n$ to at least three.
Intersect the complement of the closures in
Proposition~\ref{prop:avoid} with the smoothness open. These are
nonempty opens of affine space, so the intersection has a rational
point over an infinite field. Equivalently, even after extension to
an algebraic closure, tuples with coordinates in the original infinite
field are Zariski dense. The scheme calculation gives \eqref{eq:scheme}.
A smooth hypersurface in this ambient dimension is geometrically
integral, since two distinct hypersurface components must meet and
a repeated factor prevents smoothness. By adjunction its canonical
bundle is $\OO_Y(d-nr)$, so it is Fano.
\end{proof}

For fixed $n,b,d,r$ as above the same smooth result holds for a
fixed input over sufficiently large finite fields. Indeed take affine
charts for the first incidence of singular points and product charts
for the Segre incidence. The equations are linear in the tuples and
polynomial of bounded degree in the point parameters. In both cases
the rank exceeds the parameter dimension. Lemma~\ref{lem:count} gives
a failure fraction $O_{n,b,d,r}(q^{-1})$. For the plane tests it
gives the same bound, so some tuple suffices. This last argument
does not give a uniform field-size bound as $r$ grows.

\section{A single integral family}

Over $\ZZ$ we need a tuple that avoids every bad incidence both in
characteristic zero and modulo every prime. The excess of at least
two in Proposition~\ref{prop:avoid} makes this possible. We give the
specialization argument to specify exactly which local hypotheses
are needed. For related results on coprime values of several-variable
polynomials see Bodin and D\`ebes \cite{BD}.

\begin{lemma}[Integral avoidance]\label{lem:integral}
Let $\mathcal E\subset \AAf^N_{\ZZ}$ be a constructible set whose
generic fiber has closure of codimension at least two. Suppose that
for every prime $\ell$ there is a tuple in $\FF_\ell^N$ outside
$\mathcal E$ geometrically. Then there is a tuple in $\ZZ^N$ avoiding
$\mathcal E$ geometrically over $\QQ$ and modulo every prime. One may
also require the tuple to lie in a prescribed nonempty Zariski open
set in characteristic zero, even over an extension of $\QQ$.
\end{lemma}
\begin{proof}
Choose relatively prime nonzero $A,B\in\ZZ[x_1,\ldots,x_N]$ over
$\QQ$ vanishing on the generic bad closure. To do so, first choose
any nonzero $A$ in the ideal of that closure. The ideal is contained
in none of the principal prime ideals given by the irreducible factors
of $A$. Choose a rational linear combination avoiding them all,
then clear denominators. If the closure is empty take $A=B=1$.
Outside finitely many primes every bad point is still a common zero
of $A,B$. Indeed the constructible image on $\Spec\ZZ$ of the part
of $\mathcal E$ outside their common zero set omits the generic point.
Such a constructible image is finite.

If $A$ is constant, only the exceptional primes and its prime divisors
need to be considered. Prescribe good residues there and use Zariski
density of the resulting integer lattice. Otherwise choose a
primitive integral direction where the highest homogeneous part of
$A$ is nonzero. Extend this direction to a unimodular basis. In the
new coordinates $(w,T)$ the leading coefficient in $T$ of $A$ is a
nonzero constant integer. Then
\[
                         D(w)=\operatorname{Res}_T(A,B)
\]
is a nonzero polynomial, by relative primality over $\QQ(w)$.
This also applies if $B$ is independent of $T$.

Add to the exceptional primes the divisors of the leading coefficient
and all primes at most $\deg A$. At each exceptional prime choose
a good tuple of residues for $(w,T)$. Let $H(w,T)$ be a nonzero
polynomial whose nonvanishing ensures membership in the desired
characteristic-zero open set. Choose integral $w$ in the specified
classes keeping $D(w)\ne0$ and keeping one nonzero coefficient of
$H$ in $T$ nonzero. This is possible because a product of infinite
arithmetic progressions is Zariski dense, also over a field extension
of $\QQ$.

At nonexceptional primes only divisors of $D(w)$ can now cause a
simultaneous zero. For each of these finitely many primes $\ell$,
the polynomial $A(w,T)$ has unit leading coefficient and degree
less than $\ell$. Choose a residue of $T$ where it is nonzero.
Combine all the prescriptions by the Chinese remainder theorem,
then avoid the finitely many characteristic-zero roots of $H(w,T)$.
Nonvanishing of $D(w)$ excludes a common root in characteristic zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:integral}]
Use as $\mathcal E$ the union over the charts and ranks in
Section~4 of the images in tuple space of the enlarged incidences.
These images are constructible by the constructible image theorem.
All charts, frame substitutions, formal-value formulas and rank
inequalities are defined over $\ZZ$. The tuple dimension is independent
of the values of the input quadrics. In particular the witnesses
include the $D$ coefficients of these quadrics even for a tuple
chosen over a prime field.

Proposition~\ref{prop:avoid} verifies both hypotheses of
Lemma~\ref{lem:integral} uniformly for large $r$. For each prescribed
characteristic-zero list, Section~\ref{sec:avoid} gives a nonempty
open in tuple space for smoothness. Take their intersection over a
common extension field. A common extension exists by taking residue
fields of tensor products of the finitely many fields over $\QQ$.
If no list was specified, one may add the zero list. The integral
avoidance lemma supplies a single integral tuple.

The resulting equation \eqref{eq:linear} depends affine-linearly
on the coefficients of the $q_j$. Its plane scheme over the total
base is the one asserted, by the formal test of Section~4 at each
point. To spell out passage to arbitrary residue fields, the absence
of bad geometric points for each reduction of the tuple excludes
every finite-type witness over every extension of that prime field.
The same applies in characteristic zero. In the local ring at any
point on the proposed family, failure of generation would supply a
witness over an algebraic closure of its residue field. Off the family
any extra point would supply a witness from the plane test. This
proves equality before any base change.

The specialized equation is nonzero at every geometric parameter.
Otherwise every $r$-space would lie on the hypersurface, including
spaces containing a rank-two matrix, which the prescribed ruling
excludes. For flatness consider the homogeneous coordinate ring over
the base. In each degree the presentation of its graded piece is
multiplication by $f$ between two finite free modules, taking the
source to be zero in degrees less than $d$. Each fiber map is injective
since the specialized polynomial is nonzero. A maximal minor is thus
a unit locally at each point, giving a locally free cokernel. The
graded algebra is flat, and localization followed by passage to degree
zero on each standard projective chart preserves flatness. This proves
the theorem.
\end{proof}

\subsection{Consequences over rings}

\begin{corollary}\label{cor:integer}
Every projective scheme $Z$ over $\ZZ$ is the full relative scheme of
rank-$r$ planes on a flat hypersurface of fixed degree $d\ge3$ with
smooth Fano generic fiber, for all sufficiently large $r$. Every
finitely presented affine scheme over $\ZZ$ occurs on a single
specified Pl\"ucker chart of such a plane scheme.
\end{corollary}
\begin{proof}
For the first assertion take the list from
Lemma~\ref{lem:veronese} and prescribe its generic value in
Theorem~\ref{thm:integral}. For the second, replace the defining
polynomials by a system of equations of degrees at most two. Introduce
variables for successive sums and products in expressions for the
polynomials. Their defining equations determine each new variable
uniquely over every ring. Homogenize all equations to degree two using
one more variable $x_0$. The resulting projective scheme has the
given affine scheme as the open $x_0\ne0$. The Pl\"ucker coordinate
for the full row indexed by $x_0$ pulls back to $x_0^r$ under the
ruling. Its principal open is precisely the specified one.
\end{proof}

\begin{example}
The equation $u_1^2=0$ in a projective line, with coordinates
$u_0,u_1$, gives a double point on the chart $u_0\ne0$. Over a field
the corresponding hypersurface of Theorem~\ref{thm:infinite} has
exactly one geometric rank-$r$ plane and its plane scheme has length
two. Over $\ZZ$ the chart construction with equation $\ell x=0$,
for a prime $\ell$, gives the affine scheme
$\Spec\ZZ[x]/(\ell x)$. In this case the dimension of a fiber
increases in characteristic $\ell$. The integral theorem permits this
behavior even though the hypersurface itself is flat.
\end{example}

\section{How far can the ruling persist?}
\label{sec:limits}

The next restriction needs no smoothness hypothesis. Work over an
algebraically closed field. Let $V$ have dimension $r$, and let
$Y\subset\PP(U\otimes V)$ be a degree-$d$ hypersurface containing
$\PP(L_u)$ for some $[u]$. Assume $Y$ has a point outside this space.

\begin{proposition}\label{prop:obstruction}
If $2\le m\le r$ and
\[
                       r>m-2+\binom{m+d-3}{d-2},
\]
then $Y$ contains a rank-$m$ plane which has no fixed left factor.
\end{proposition}
\begin{proof}
Choose $x$ representing a point of $Y$ outside $\PP(L_u)$. We will
span a plane with $x$ and $m-1$ independent vectors in $L_u$. Suppose
$x,y_1,\ldots,y_j$ have already been chosen with their span on $Y$,
where $0\le j\le m-2$ and $y_i\in L_u$. To adjoin $y\in L_u$ require
\[
          f\left(t_0 x+\sum_{i=1}^j t_i y_i+t_{j+1} y\right)=0
\]
as a polynomial in the $t_i$. The coefficients with no $t_{j+1}$
vanish by induction, and those with no $t_0$ vanish since $Y$ contains
$\PP(L_u)$. At most $\binom{j+d-1}{d-2}$ coefficients remain, counting
the monomials divisible by $t_0t_{j+1}$. They are homogeneous of
positive degree in $y$. Their common zero set in $L_u$ has dimension
at least $r-\binom{j+d-1}{d-2}>j$, by the height theorem. Choose $y$
outside the span of the $y_i$.

At the end, the new space contains a nonzero vector with left factor
$u$, but also contains $x\notin L_u$. It cannot have any fixed left
factor.
\end{proof}

For cubic hypersurfaces the obstruction reads $r\le2m-2$ if the
ruling describes every rank-$m$ plane. For $d>3$,
Theorem~\ref{thm:infinite} and Proposition~\ref{prop:obstruction}
locate the transition at order $r^{1/(d-2)}$ in $m$. The constants
need not agree.

We will also use the following basic boundary for a smooth
hypersurface, independent of any ruling.

\begin{lemma}\label{lem:half}
If a smooth degree-$d$ hypersurface in $\PP^{N-1}$, $d\ge2$, contains
a geometric rank-$v$ plane, then $N\ge2v$. If $d\ge3$ and $N=2v$,
the rank-$v$ plane scheme is finite \'etale over the ground field.
More generally, for $d\ge3$ its tangent dimension at each such plane
is at most $v(N-2v)$.
\end{lemma}
\begin{proof}
In coordinates adapted to the plane the $N-v$ normal derivatives
restrict to forms of degree $d-1$ on the plane without a common
projective zero. The tangential derivatives vanish there, so this
follows from smoothness. The height theorem gives $N-v\ge v$.
Over the algebraic closure choose $v$ linear combinations of the
normal derivatives with no common projective zero. Indeed a point
imposes one independent condition on each combination, while points
vary in dimension $v-1$. These forms are a homogeneous system of
parameters in a polynomial ring, hence a regular sequence. Complete
their coefficient rows to a basis of the normal coordinate space.

The tangent equations in a graph chart say exactly that the $N-v$
normal derivatives, multiplied by the $N-v$ unknown linear forms,
sum to zero. The first $v$ derivatives admit no nontrivial linear
syzygies when $d-1\ge2$. This follows from the Koszul resolution,
whose first relations have coefficients of degree $d-1$. Thus the
remaining $N-2v$ linear forms determine a tangent vector injectively.
At equality the projective plane scheme has zero tangent space at
every geometric point. It is then finite and geometrically reduced,
hence finite \'etale.
\end{proof}

\section{A smooth equation in characteristic \texorpdfstring{$p$}{p}}
\label{sec:frobenius}

We turn to Theorem~\ref{thm:frob}. The count in
Section~\ref{sec:avoid} cannot settle smoothness on small fields because
outside the base locus the number of first jet conditions exceeds
the parameter dimension by only one. We instead make smoothness
independent of all subsequent choices.

Fix $P\ge2$ divisible by $p$. All estimates below are for fixed $P$ and
fixed format of the input list of quadrics. The field of definition
of the equation will be $\FF_p$ with the list coefficients as
parameters. Pointwise arguments can be made over algebraically
closed extensions. We use new letters for the blocks of coordinates
in this construction.

\begin{lemma}\label{lem:power}
Over an algebraically closed field let $\pi_q: \AAf^h\to\AAf^h$
raise every coordinate to a fixed positive integral power $q$.
The inverse image of a linear subspace of codimension $j$ has
codimension $j$. For any linear subspace $W$ of dimension $w$,
the linear span of $\pi_q(W)$ has dimension at least $w$.
\end{lemma}
\begin{proof}
The coordinate power map is finite and surjective. The first
assertion follows by base change to the subspace and preservation
of dimension under finite surjections. The restriction to $W$
is also finite onto its image and hence that image has dimension $w$.
\end{proof}

The lemma lets us use exponents divisible by $p$ even when they
are not powers of $p$. We will use that the derivative of $x^P$
vanishes, and will keep the nonlinear power maps in the dimension
estimates.

\subsection{A fixed set of quadratic forms}

Pad the input variables to an even number $n\ge4$ so that the desired
zero scheme lies entirely in the first half of the coordinates.
As in Lemma~\ref{lem:veronese}, include all products of an added
coordinate with every coordinate. Fix $t>8n^2$ and put
\[
             U=k^n\otimes k^t,\qquad M=nt,\qquad
             L_u=u\otimes k^t .
\]
Use the list of quadrics $\cQ$ of Section~\ref{sec:ruling} on $U$,
including the padding equations. Its length is constant as the
desired rank $r$ grows. Write $x_\nu,y_\nu$ for corresponding
entries in the first and second halves of the rows of $U$, and set
\[
              R(U)=\sum_\nu (x_\nu^P y_\nu+y_\nu^P x_\nu).
\]
The gradient consists of the $P$-th powers of all coordinates in
a permuted order. On every prescribed $L_u$ the polynomial vanishes,
also over the coefficient scheme, by the padding.

\begin{lemma}\label{lem:T}
For a geometric subspace $T\subset U$ of dimension $t'\ge t$, let
$b_T$ be the dimension of the span of $\cQ|_T$. Then
\[
                         b_T\ge t'-t ,
\]
with equality only if $t'=t$ and $T=L_u$ for a point of the given
zero scheme. In $\Gr(t,U)$ the coefficients of the restrictions
of the quadrics generate the ideal of that family locally at every
prescribed point.
\end{lemma}
\begin{proof}
If $t'>t$, a row has rank $v\ge t'/n$ on $T$, and on its kernel a
second row has rank $w\ge(t'-v)/(n-1)$. The polar values of the
minors give
\[
                b_T\ge vw/4
                    \ge\frac{t'}{4n(n-1)}(t'-v)>t'-t
\]
by \eqref{eq:wedge}, $v\le t$ and $t>8n^2$.
For $t'=t$ apply Lemma~\ref{lem:minor} with the second factor of
dimension $t$. If all minors vanish then $T=L_u$, and the lifts of
the input quadrics impose exactly the desired equations on $u$.

For the local statement, use the Grassmann chart with a pivot row
$v$ of $t$ variables. Each other row is $Av$. The coefficients of
$v\wedge Av$ set every off-diagonal entry of $A$ to zero and every
diagonal entry equal to the first, as one sees from the coefficients
of $v_i^2$ and $v_i v_j$. In that quotient the other equations give
the input quadrics, each multiplied by all $v_i v_j$. This is a
calculation of ideals over the entire coefficient base.
\end{proof}

\subsection{The two growing blocks}

Write
\[
              s=r-t,\qquad h=\lfloor s/10\rfloor,\qquad a=s-h .
\]
We always take $s$ sufficiently large. Use blocks of variables
$C=(C_1,\ldots,C_s)$ and $z=(z_1,\ldots,z_s)$ in addition to $U$.
We also use $C$ and $z$ for the corresponding coordinate spaces
where the meaning is clear. In either long block the first $h$
positions will be called initial, the last $h$ the tail, and the
others the middle.

Assign the forms in $\cQ$ to distinct middle positions $i$ and
write $I$ for the set of these positions and $Q_i$ for the assigned
quadrics. For each $\ell$ take
\begin{equation}\label{eq:triang}
 \begin{split}
 f_\ell(C)&=C_\ell^P+G_\ell(C),\qquad G_\ell=0\quad(\ell\le h),\\
 G_\ell&\in(C_i: i\le a,\ i<\ell)\qquad(\ell>h),
 \end{split}
\end{equation}
with $G_\ell$ homogeneous of degree $P$. We will give the choices
below. Define
\begin{equation}\label{eq:equation}
 \begin{split}
 F={}&R(U)+\sum_{\ell=1}^s z_\ell f_\ell(C)
        +\sum_{j=1}^h (C_{a+j}+z_{a+j})z_j^P\\
     &+\sum_{i=1}^a C_i z_{i+h}^P
        +\sum_{i\in I} C_i^{P-1} Q_i(U).
 \end{split}
\end{equation}
The ambient vector dimension equals
\[
                  2s+M=2r+(n-2)t.
\]
The subspaces $C\oplus L_u$ in $z=0$ for the prescribed $u$ lie
on $V(F)$. They form a closed family in the relative Grassmannian
since the space of planes containing $C$ and contained in $z=0$
is naturally $\Gr(t,U)$ and the ruling is a closed immersion there.

\begin{lemma}\label{lem:smooth}
Every choice in \eqref{eq:triang} makes \eqref{eq:equation} smooth
over the coefficient base. Moreover $f_1,\ldots,f_s$ form a regular
sequence over each geometric field. Any $j$ independent linear
combinations of them have height $j$.
\end{lemma}
\begin{proof}
At a common geometric zero of the partial derivatives, first take
derivatives in $z_1,\ldots,z_a$. They successively force the first
$a$ coordinates of $C$ to vanish, since each monomial of $G_\ell$
has an earlier factor. Differentiation in $C_{a+j}$ preserves
such a factor in every $G_\ell$ and differentiation of a $P$-th
power gives zero. The tail $C$ derivatives therefore force
$z_j^P=0$ for $j\le h$. Now the tail $z$ derivatives force the tail
$C$ entries to vanish. The $U$ derivatives give $U=0$ since
$P-1\ge1$. Finally all the remaining $C$ derivatives give
$z_{i+h}^P=0$, because the derivatives of the $G_\ell$ have positive
degree and the $Q_i$ vanish at zero. No projective point remains.
The relative hypersurface Jacobian criterion proves smoothness.

The same succession in the equations $f_\ell=0$ gives $C=0$.
Thus they form a homogeneous system of parameters in a polynomial
ring. The ring is Cohen--Macaulay, so the sequence is regular.
Independent combinations can be completed to an invertible change
of the generators, whose full sequence is again a homogeneous
system of parameters. This proves the height assertion.
\end{proof}

\section{Choosing the triangular forms}\label{sec:choose}

We arrange two properties of \eqref{eq:triang} while retaining
enough free coefficients to apply Lemma~\ref{lem:count}.
Both properties must hold over the algebraic closure.
\begin{enumerate}
\item[(i)] The $f_\ell$ are linearly independent modulo the ideal
$(C_i:i\in I)$.
\item[(ii)] If $\lambda\in k^s$ has a nonzero entry outside the
initial block, then the polynomial $\sum_\ell\lambda_\ell f_\ell$
cannot vanish identically on a linear subspace of codimension less
than $s/10^6$.
\end{enumerate}

Let $b_1=\lfloor h/8\rfloor$. Choose disjoint blocks $A,B$ each
of length $b_1$ among the initial coordinates and choose distinct
coordinates $D_1,\ldots,D_{b_1}$ among the other initial positions.
For each $\ell\in I$ reserve a different monomial
$C_d^{P-1}C_e$ with $d\ne e$ among the initial coordinates outside
$A,B$ and the $D_i$. There is room since $|I|$ is fixed. Use this
monomial with coefficient one in $G_\ell$ and nowhere else.
Use no pure powers in any $G_\ell$. The surviving pure powers and
these reserved monomials give (i).

\subsection{A matrix with a uniform rank bound}

Construct a $b_1$-by-$b_1$ matrix $E(\lambda)$ of linear forms in
$\lambda_{h+1},\ldots,\lambda_s$. Split these entries into batches
of length at most $500$, with only the last possibly shorter.
Assign each batch to a different diagonal $j-i$ of length at least
$b_1/2$. For large $s$ this is possible since the number of such
diagonals is at least $b_1$ and
$\lceil(s-h)/500\rceil\le b_1$. Along each chosen diagonal repeat
the batch in order until the end of the diagonal. Leave all other
entries zero.

If a batch is nonzero, choose the largest diagonal offset with a
nonzero entry. There are at least $\lfloor b_1/1000\rfloor$
nonzero entries on that diagonal. Taking the corresponding rows and
columns in increasing order yields a triangular submatrix with those
entries on its diagonal, since all larger offsets vanish. Hence
\begin{equation}\label{eq:Erank}
               \rank E(\lambda)\ge \lfloor b_1/1000\rfloor
\end{equation}
whenever one of the last $s-h$ coefficients of $\lambda$ is nonzero.

Prescribe all terms involving both $A$ and $B$ in
$\sum_\ell\lambda_\ell G_\ell$ to be
\begin{equation}\label{eq:cross}
              \sum_{i,j} E_{ij}(\lambda) A_i B_j D_i^{P-2}.
\end{equation}
These terms use only initial coordinates and occur only for
$\ell>h$, so they respect \eqref{eq:triang}. The mixed second
derivative matrix for the $A,B$ blocks is
$\operatorname{diag}(D_i^{P-2}) E(\lambda)$.

Suppose the combination in (ii) vanishes identically on a subspace
of codimension $k_0$. At any point of that subspace its full Hessian
is zero as a bilinear form on pairs of directions in the subspace,
by restricting before differentiating. Its rank is at most $2k_0$,
as seen in a basis adapted to the subspace. At most $k_0$ of the
independent coordinates $D_i$ vanish identically on the subspace.
Choose a geometric point where all the others are nonzero. When
$P>2$ at most $k_0$ rows of the mixed derivative matrix are lost.
When $P=2$ its diagonal multiplier is the identity. Consequently
\[
                         3k_0\ge \lfloor b_1/1000\rfloor .
\]
This implies (ii) for sufficiently large $s$. The argument is valid
in characteristic two because only mixed derivatives of the displayed
terms are needed.

\subsection{The free coefficients}

For every $\ell>h$ allow independent coefficients on all distinct
monomials of the form
\begin{equation}\label{eq:free}
          C_i C_j C_k^{P-2},
 \qquad i\le a,\quad i<\ell,\quad j,k\text{ outside }A\cup B ,
\end{equation}
omitting pure powers and all reserved monomials. For $P=2$ the last
factor is one. Coincident monomials are entered only once for a given
$\ell$. No allowed monomial involves both $A$ and $B$, since it has
at most one factor from their union. Set unspecified coefficients to
zero. Neither property (i) nor property (ii) is affected. All fixed
choices so far can be made over $\FF_p$.

\section{Planes with small projection to the second block}
\label{sec:small}

Let $\Pi$ be any geometric rank-$r$ plane on \eqref{eq:equation},
where $r=s+t$. Write
\begin{align*}
 W&=\pr_z\Pi,                   & j&=\dim W,\\
 K&=\Pi\cap C,                  & k_0&=s-\dim K,\\
 T&=\pr_U(\Pi\cap\{z=0\}),      & t'&=\dim T.
\end{align*}
Counting dimensions of the two projection kernels gives
\begin{equation}\label{eq:k}
                         k_0=j+t'-t\le j+M .
\end{equation}
For $c\in K$ and $v\in\Pi$, the coefficient of $\tau$ in
$F(c+\tau v)$ is
\[
                         \sum_\ell z_\ell(v) f_\ell(c).
\]
It vanishes. Thus $K$ lies in the common zero set of $j$
independent linear combinations of the $f_\ell$, whence
$k_0\ge j$ by Lemma~\ref{lem:smooth}. In particular $t'\ge t$.

\begin{proposition}\label{prop:small}
Put $\delta=10^{-7}$. For all sufficiently large $s$, every plane
with $j<\delta s$ is one of the prescribed planes $C\oplus L_u$.
\end{proposition}
\begin{proof}
By \eqref{eq:k}, $k_0<s/10^6$ for large $s$. Property (ii) forces
$W$ to be supported on the first $h$ slots. Since the corresponding
$f_\ell$ are pure $P$-th powers, the coefficient of $\tau$ yields
$j$ independent linear combinations of $P$-th powers of initial
coordinates vanishing on $K$. These have codimension $j$ by
Lemma~\ref{lem:power}.

For $v\in\Pi$ with $z(v)=0$, the coefficient of $\tau^2$ gives
\[
                      \sum_{i\in I} c_i^{P-1} Q_i(U(v))=0 .
\]
The span of the evaluation vectors $(Q_i(U(v)))_{i\in I}$ has
dimension $b_T$. Indeed its annihilator consists exactly of the
linear combinations vanishing on $T$, since the geometric field is
infinite. Thus $K$ satisfies $b_T$ independent combinations of
$(P-1)$-st powers in the middle slots. These have codimension $b_T$
there by the finite surjective coordinate power map.

For arbitrary $v\in\Pi$ take the coefficient of $\tau^P$. The
terms $z_\ell f_\ell$ contribute zero to this coefficient. Indeed
only the initial $z$ coordinates can be nonzero, and in
$(c_\ell+\tau C_\ell(v))^P$ the coefficient at $\tau^{P-1}$ is
zero since $p\mid P$. We get
\[
       \sum_{l=1}^h c_{a+l} z_l(v)^P+
       (P-1)\sum_{i\in I} c_i C_i(v)^{P-2}Q_i(U(v))=0 .
\]
These are linear in $c$. Their coefficients on the tail have rank
at least $j$, by Lemma~\ref{lem:power} applied to $W$. Eliminate $j$
tail coordinates. The earlier equations in the initial and middle
coordinates are unchanged. When $P=2$ the last two arguments use
the same coefficient of $\tau$, first on a kernel and then on
vectors projecting to a basis of $W$. Independence follows from
the tail coordinates in exactly the same way.

Altogether
\[
                    j+t'-t=k_0\ge 2j+b_T .
\]
By Lemma~\ref{lem:T} we have $b_T\ge t'-t$, so $j=0$ and equality
holds in that lemma. It follows that $t'=t$, $T=L_u$ for a prescribed
point $[u]$, and $K=C$. The only possible plane is $C\oplus L_u$.
\end{proof}

\section{Excluding the other geometric planes}
\label{sec:large}

For a plane $\Pi$ with $j\ge\delta s$, let $c_i$ denote the rank on
$\Pi$ of the first $i$ coordinates of $C$, and let $d_i$ denote
the rank on $\Pi$ of the $z$ coordinates strictly after $i$.
In this section we first derive necessary rank conditions for
$\Pi$ to lie on a hypersurface of the form \eqref{eq:equation}.
The conditions depend only on $\Pi$. We then vary the free
coefficients for each fixed plane satisfying them.

\begin{lemma}\label{lem:cut}
Set $\epsilon=\delta/10$. For a rank-$r$ plane on
\eqref{eq:equation} with $j\ge\delta s$ and $s$ sufficiently
large,
\begin{equation}\label{eq:cut}
 c_a\ge h/2-M,\qquad
 \text{some }i\le a\text{ satisfies }\quad
 c_i\ge\epsilon s,\quad d_{\max(i,h)}\ge\epsilon s .
\end{equation}
\end{lemma}
\begin{proof}
First impose $C_{\le a}=0$ and $U=0$ on $\Pi$. The $s-2h$ middle
$z$ entries are free of the resulting equation. In the remaining
three blocks of length $h$, write
\[
 A'=C_{\rm tail},\qquad B'=z_{\rm tail},\qquad D'=z_{\le h}.
\]
The restricted polynomial is
\begin{equation}\label{eq:three}
             \sum_l\bigl( ((A'_l)^P+(D'_l)^P)B'_l
                                     + A'_l(D'_l)^P\bigr).
\end{equation}
We show that a linear subspace $E$ on which \eqref{eq:three} vanishes
has dimension at most $3h/2$. Let $W$ be its projection to
$(A',D')$ of dimension $w$ and let the pure $B'$ kernel have dimension
$b'$. Varying only the kernel shows that
\[
             \psi(A',D')=\bigl((A'_l)^P+(D'_l)^P\bigr)_{l=1}^h
\]
maps $W$ into the annihilator of that kernel. Hence the zero locus of
$\psi$ on $W$ is given by at most $h-b'$ homogeneous equations.
Its dimension is at least $w-h+b'$.

Set-theoretically this locus is the finite union of the linear spaces
\[
 W\cap\{ A'_l=\zeta_l D'_l\ \ (1\le l\le h)\},
                  \qquad \zeta_l^P=-1 .
\]
On each of these spaces, choose any lift to $E$ to see from
\eqref{eq:three} that
$\sum_l\zeta_l(D'_l)^{P+1}=0$. The projection to $D'$ is injective
on the graph, and this diagonal form defines a smooth hypersurface
since $p\mid P$ and each $\zeta_l\ne0$. Lemma~\ref{lem:half}
bounds the dimension by $h/2$, proving $w+b'\le3h/2$. We obtain
\[
                     r-c_a-M\le s-2h+3h/2=s-h/2 ,
\]
proving the first bound.

Choose the least $i$ with $c_i\ge\epsilon s$. Then $i\le a$ and
$c_i\le\epsilon s+1$. Suppose $d_{\max(i,h)}<\epsilon s$.
Restrict $\Pi$ further by
\[
                  U=0,\qquad C_{\le i}=0,\qquad
                  z_{>\max(i,h)}=0 .
\]
Here we start afresh from $\Pi$, so the dimension loss is at most
$L=M+2\epsilon s+1$. All terms $z_\ell G_\ell$ disappear by the
triangular rule. We distinguish two cases.

If $i\le h$, the equation becomes
\[
                 \sum_{\ell=1}^h
                  (C_\ell^P z_\ell+C_{a+\ell} z_\ell^P)=0 .
\]
Write $d'$ for the rank of the remaining $z$ projection.
We have $d'\ge j-L$. Its kernel consists of pure $C$ vectors.
Pair such a vector with a vector of the restricted subspace in
the displayed form by introducing two scalar variables. The
coefficients of the two different bidegrees $(P,1)$ and $(1,P)$
give $d'$ independent combinations of pure powers on the initial
$C$ coordinates and at least $d'$ independent linear conditions
on the tail $C$ coordinates. In the second bidegree a potential
cross term from $C_\ell^P z_\ell$ has coefficient $P=0$ in the
field. The bound on the number of tail conditions follows by
applying Lemma~\ref{lem:power} to the remaining $z$ projection.
By the same lemma the initial conditions have codimension $d'$.
Hence the kernel
has dimension at most $s-2d'$, and $r-L\le s-d'$. This implies
$j+t\le2L$, which contradicts $j\ge\delta s$ for large $s$.

If $i>h$, all terms $C_l z_{l+h}^P$ vanish since
$l+h\le i$ forces $l\le i$. The equation becomes
$\sum_{l=1}^h C_{a+l}z_l^P=0$. Write $d'$ for the rank of the
projection to the first $h$ entries of $z$. Its kernel has $C$
projection of dimension at most $s-i-d'$ by pairing the tail
with the $P$-th powers of those $z$ entries, whose span has
dimension at least $d'$ by Lemma~\ref{lem:power}. This uses $i\le a$.
At most $i-h$ additional $z$ slots remain in that kernel. The
dimension is therefore bounded by
$d'+(s-i-d')+(i-h)=s-h$, again smaller than $r-L$.
\end{proof}

\begin{proposition}\label{prop:large}
For all sufficiently large $s$ there is a choice of the free
coefficients over $\FF_p$ for which no plane with $j\ge\delta s$
lies on \eqref{eq:equation}, simultaneously for all geometric
values of the input quadrics.
\end{proposition}
\begin{proof}
Fix a plane satisfying \eqref{eq:cut}. We use three subspaces of its linear forms.
\begin{enumerate}
\item the span of $C_1,\ldots,C_i$,
\item the span of $z_\ell$ for $\ell>\max(i,h)$,
\item the span of the $C$ coordinates outside $A\cup B$.
\end{enumerate}
Their dimensions are at least $\epsilon s$, $\epsilon s$ and
$h/2-M-2b_1$, respectively. Each lower bound is a positive constant
times $s$ for $s$ large. The span of products of one form from each
space has dimension at least the product of the dimensions divided
by six. Indeed choose a common order on the variables of the plane,
and bases of the three spaces with distinct leading variables within
each basis. A leading monomial can come from at most six orderings.
This does not require the subspaces to be disjoint.

Choose a coordinate $C_k$ in the third group whose restriction
is nonzero, and multiply these products by $C_k^{P-2}$. This is
injective on the polynomial ring of the plane. Before restriction
the products are spanned by the monomials
\[
                    z_\ell C_{i'} C_{j'} C_k^{P-2}
\]
with $i'\le i<\ell$, $\ell>h$, and $j',k$ outside $A\cup B$.
By \eqref{eq:free} the coefficient map includes all these
monomials except the pure-power and reserved exclusions in each
$G_\ell$. At most $s(s+|I|)$ monomials are lost. Therefore the
linear part of the restriction map in the free coefficients has
rank at least $\gamma s^3$ for some fixed $\gamma>0$ and all
large $s$.

Now use the entries of a spanning frame for $\Pi$ as geometric
parameters, together with the coefficients of the input quadrics.
The number of parameters is $r(2s+M)+O(1)=O(s^2)$. The vanishing
of the restricted equation is an affine-linear system on the free
coefficients, with entries of bounded polynomial degree in these
parameters. Adjoin the constant column as in
Remark~\ref{rem:ratio}. A plane as in the statement would give a
witness of rank at least $R=\lfloor\gamma s^3\rfloor$, by
Lemma~\ref{lem:cut} and the preceding count. The fraction of bad
free tuples over $\FF_p$ is at most $p^{1-R/2}$ for all large $s$.
Thus a single tuple works. Emptiness of the geometric incidence
persists under all extensions, since the incidence is constructible
of finite type over the prime field.
\end{proof}

\section{The local calculation for the smooth family}
\label{sec:local}

It remains to recover the scheme structure of the family in
Theorem~\ref{thm:frob}. The common $C$ block in the prescribed planes
makes its infinitesimal motions particularly important. Even if all
geometric planes contain $C$, the defining equations could in principle
permit a first-order deformation moving this block.

Work in a Grassmann chart over the full coefficient space with
pivot coordinates $C$ and one pivot row $v$ of $U$. In that chart
a moving plane is given by
\begin{equation}\label{eq:localgraph}
               U=w(v)+T_0(C),\qquad z=\alpha(C)+\beta(v).
\end{equation}
The pivot row of $w$ is $v$ and that of $T_0$ is zero. The maps in
\eqref{eq:localgraph} are linear in the indicated variables, with
entries in the chart ring. At a prescribed point $w$ specializes to
$w_0(v)=u\otimes v$, with pivot coordinate of $u$ equal to one.

Let $J$ be the ideal of the prescribed family in the local ring,
$\mm$ its ambient maximal ideal, and $J_F\subset J$ the ideal of the
coefficients of the restricted $F$. Lemma~\ref{lem:T} gives two groups of generators of $J$.
\begin{itemize}
\item the entries of $T_0,\alpha,\beta$,
\item the coefficients of $Q_i(w(v))$ for $i\in I$.
\end{itemize}
We work in the residue vector space $E=J/(J_F+\mm J)$,
extending the residue field to an algebraic closure for the argument.
An equation with entries in $E$ means that the class of each
coefficient is zero. We decompose the restricted form according to
bidegree in $(C,v)$.

\subsection{Eliminating the second block}

In bidegree $(P+1,0)$ only
\[
                         \sum_\ell f_\ell(C)\alpha_\ell(C)=0
\]
remains in $E$. All other potential terms contain a product of two
elements of $J$. The regular sequence of Lemma~\ref{lem:smooth} has
no linear syzygies because $P\ge2$. Applying arbitrary linear
functionals to $E$ proves $\alpha=0$ in $E$.

In bidegree $(P,1)$ the equation is
\begin{equation}\label{eq:mixed}
 \sum_\ell f_\ell(C)\beta_\ell(v)+
       \sum_{i\in I} C_i^{P-1}\,dQ_i(w_0(v))T_0(C)=0.
\end{equation}
Here $dQ_i$ uses the residue value of the coefficients. In fact,
$R(w(v)+T_0(C))$ contributes in this bidegree only terms with
$P$ factors of $T_0$, and powers $z_\ell^P$ belong coefficientwise
to $J^2$. Setting $C_i=0$ for $i\in I$ in \eqref{eq:mixed} and
using property (i) proves $\beta=0$ in $E$.

\subsection{Eliminating motion of the common subspace}

Apply a linear functional on $E$ to the remaining term of
\eqref{eq:mixed}. Denote the resulting linear map by
$T:C\to U/L_u$. The quotient is legitimate since
$dQ_i(w_0(v))$ vanishes on $L_u$ for all $v$. Conversely, the common
annihilator in $U$ of all these differentials as $i,v$ vary is
precisely $L_u$. To see this, change row basis so that $u$ is the
first vector. The new minors are linear combinations of the old.
On a class $x\in U/L_u$ the differentials of minors between the
first and the $l$-th rows take the form
\[
                  v_b x_{lc}-v_c x_{lb},\qquad l>1,\quad b\ne c.
\]
These separate all classes as $v$ varies.

If $P>2$, the monomials $C_i^{P-1}C_j$ for ordered pairs $(i,j)$
are distinct. Comparing coefficients proves that each column of
$T$ is in the common annihilator, so $T=0$.

For $P=2$ define the linear map $q:C\to\operatorname{span}(\cQ)$
by $q(C)=\sum_{i\in I}C_i Q_i$, with all quadrics specialized at
the point. We now have
\[
                       d(q(C))(w_0(v))T(C)=0 .
\]
On polarizing in $C$ and taking one argument in $\ker q$, we see
that $T$ vanishes there by the common annihilator calculation.
Thus $T=H\circ q$ for a linear map $H$ on the span of the quadrics.
The polarized equation becomes
\begin{equation}\label{eq:polar}
     dQ(w_0(v))H(Q')+dQ'(w_0(v))H(Q)=0
\end{equation}
for all $Q,Q'$ in that span.

Take $Q$ a minor between rows one and $l$ in columns $b,c$, in
the new row basis. Fix an arbitrary row $l'>1$ and column $d$.
Choose $f\notin\{b,c,d\}$, possible since $t\ge4$. Let $Q'$ be
the minor between rows one and $l'$ in columns $d,f$. The first
summand in \eqref{eq:polar} has no $v_f$ coefficient. In the
second that coefficient is, up to sign, $H(Q)_{l'd}$. It follows
that $H(Q)=0$ for every minor of this kind. Pairing these minors
with arbitrary $Q'$ in \eqref{eq:polar} proves $H(Q')=0$ by the
same separation of classes. This proves $T=0$ in the cubic case
as well.

The pivot row of the original $T_0$ is zero, so its columns in
$U$ are recovered injectively from their classes in $U/L_u$.
As the functional on $E$ was arbitrary, $T_0=0$ in $E$.

\subsection{Recovering the quadrics}

The remaining terms of bidegree $(P-1,2)$ are
\[
                       \sum_{i\in I} C_i^{P-1} Q_i(w(v))=0
                       \quad\text{in }E .
\]
In fact every contribution from $R$ to this bidegree has at least
one factor of $T_0$, already eliminated. The displayed powers are
distinct, so all coefficients of every $Q_i(w(v))$ vanish in $E$.
All generators have now been accounted for. Hence $E=0$ and
Nakayama's lemma gives $J=J_F$.

\begin{proof}[Proof of Theorem~\ref{thm:frob}]
Use the choice of Proposition~\ref{prop:large}. All geometric planes
are now as in Proposition~\ref{prop:small}. The local calculation
identifies their full relative scheme over the affine space of input
coefficients, so the identity survives arbitrary base change. The
hypersurface family is smooth by Lemma~\ref{lem:smooth}, and its
fibers are geometrically integral and Fano by the dimension and
adjunction arguments of Section~\ref{sec:avoid}. The added dimension
$b_0=(n-2)t$ is fixed independently of $r$.
\end{proof}

\section{Lifting from one residue characteristic}
\label{sec:lift}

The second construction has an additional consequence over fields of
characteristic zero. For every degree $d\ge3$ it realizes the prescribed
top plane scheme in ambient vector dimension $2r+O_Z(1)$. We give the
argument because deforming the ambient hypersurface alone would not
usually preserve the scheme of its planes.

\begin{theorem}\label{thm:lift}
Fix the number of variables and length of a list of quadrics, and fix
$d\ge3$. There is a constant $b_0$ such that, for all sufficiently
large $r$, there exists a family of degree-$d$ hypersurfaces in
$\PP^{2r+b_0-1}$ over an open neighborhood of the zero list in the
coefficient space over $\QQ$. The family is smooth with Fano fibers,
and its entire relative scheme of rank-$r$ planes is the projective
scheme cut out by the varying list. For each such $r$ this works also
over $\ZZ[1/N_r]$ for some positive integer $N_r$, with an open
containing the entire zero section there.
\end{theorem}
\begin{proof}
Set $P=d-1$ and choose any prime divisor $p$ of $P$. Over the integral
affine space $B_{\ZZ}$ of lists take \eqref{eq:equation} with all its
fixed coefficients lifted to integers. Use the same monomials and
lift zero coefficients to zero. Use the universal integral quadrics
with the same padding. In particular the family $\mathcal D$ of
prescribed planes $C\oplus L_u$ lies on the lifted equation
scheme-theoretically, since the terms with $z$ vanish, the second
half of the rows of $U$ vanish and every $Q_i$ vanishes. Write
$J_{\mathcal D}$ and $J_F$ for the two ideal sheaves in the relative
Grassmannian. We have
\[
                         J_F\subset J_{\mathcal D}.
\]

We claim that $J_{\mathcal D}/J_F$ vanishes at all points over
characteristic $p$ in the \emph{total} Grassmannian. Outside the
prescribed locus this is immediate from the geometric exclusion in
characteristic $p$. At a point of that locus use the calculation of
Section~\ref{sec:local} in the ambient local ring over $\ZZ$.
We detail why that calculation passes to this local ring. The list
of generators \eqref{eq:localgraph} together with the coefficients
of $Q_i(w(v))$ is valid integrally by the pivot-row calculation.
Each term of the restriction of $F$ involving $z$ or $T_0$ contains
at least one generator of $J_{\mathcal D}$. In a term with exactly
one such factor we may reduce its coefficient to the residue field
in computing the quotient by $\mm J_{\mathcal D}$. In particular
any mixed binomial coefficient divisible by $p$ in such a term
gives zero. The terms independent of these motions are
\[
                   R(w(v))+\sum_{i\in I}C_i^{P-1}Q_i(w(v)).
\]
The first has bidegree $(0,P+1)$ and the second supplies the actual
generators in bidegree $(P-1,2)$, unchanged by the lift. Thus the
equations used in the three bidegrees of Section~\ref{sec:local}
hold in the total ring modulo $\mm J_{\mathcal D}+J_F$, with
residue-field coefficients. All the linear arguments there apply
over that residue field after algebraic closure. Nakayama's lemma
now proves the claim. Equality merely on the special fiber would
not alone have sufficed for this step.

The support of $J_{\mathcal D}/J_F$ is closed. Its image on
$B_{\ZZ}$ is closed by projectivity. The locus of singular geometric
fibers of the lifted equation, including parameters where it is
identically zero, is also closed by projecting the vanishing locus
of the equation and all partial derivatives. Both images miss the
entire characteristic-$p$ fiber. Their common open complement
therefore meets the zero section in an open of $\Spec\ZZ$ containing
$p$. This open contains the generic point and omits at most finitely
many primes. Inverting their product proves the theorem. In this
open the relative Jacobian criterion gives smoothness and adjunction
gives the Fano property.
\end{proof}

\begin{corollary}\label{cor:near}
Let $Z$ be a projective scheme over a field of characteristic zero.
For every fixed $d\ge3$ there is a constant $b_0$ such that for every
sufficiently large $r$ some smooth degree-$d$ Fano hypersurface
$X\subset\PP^{2r+b_0-1}$ satisfies $F_{r-1}(X)\simeq Z$.
The same conclusion holds in characteristic $p$ if $p\mid d-1$,
including over every finite field of that characteristic.
\end{corollary}
\begin{proof}
Choose a quadratic presentation by Lemma~\ref{lem:veronese}.
For characteristic zero let $q$ denote its coefficient list.
Pull the open in Theorem~\ref{thm:lift} back along
$\lambda\mapsto\lambda q$ on the affine line. This open contains
zero. The ground field is infinite, so we can choose a nonzero
$\lambda$ in it. Scaling the list by a unit preserves the ideal
sheaf, including its nilpotent structure. In characteristic dividing
$d-1$ specialize Theorem~\ref{thm:frob} directly.
\end{proof}

The zero section here means that the variable quadrics are zero.
The fixed padding conditions and the minors remain present. This
is essential for using the common construction at the origin of the
coefficient space. The integer $N_r$ is allowed to depend on the
rank. The lifting argument gives no assertion at an arbitrary given
small prime not dividing $d-1$.

\section{Further forms of the realization}

\subsection{Incidence and extension of planes}

The geometric information in the interval of ranks determines flags
of planes and their extension maps. We record the relative version
since the vanishing of an incidence equation on points alone would
leave open a nilpotent thickening along the diagonal of the base.

\begin{proposition}\label{prop:flag}
Let $Y$ be as in Theorem~\ref{thm:infinite} or
Theorem~\ref{thm:integral}, with the prescribed scheme denoted by
$Z$ over the base $S$. Let $m_1<\dots<m_l$ lie in the range
\eqref{eq:range}. The full scheme of flags of the corresponding
planes on $Y$ is
\[
                Z\times_S\operatorname{Fl}_S(m_1,\ldots,m_l;r).
\]
Under this identification all forgetful morphisms are the usual
ones on flags, with the identity on $Z$. In particular every
rank-$m$ plane in the range lies in a unique rank-$r$ plane, also
in families over arbitrary test schemes.
\end{proposition}
\begin{proof}
For a test scheme, choose the largest plane in a flag first. It
corresponds uniquely to a line subbundle $\mathcal L$ defined by a
map to $Z$ and a rank-$m_l$ subbundle $A_l$ of the trivial bundle
of rank $r$. The largest plane is $\mathcal L\otimes A_l$.
Taking the smaller members inside it is precisely choosing a flag
in $A_l$ after tensoring by the inverse line bundle. These operations
preserve subbundles and locally free quotients. Conversely this
construction from a flag in the trivial bundle gives a flag on
$Y$, since containment in the largest plane suffices. Forgetting
the largest plane carries the new largest member to the same line
and its smaller subbundle, by \eqref{eq:scheme}. This proves all
compatibilities functorially. For the pair of ranks $m,r$ the
projection of the flag scheme to rank $m$ is an isomorphism.
\end{proof}

For example, given a family of rank-$m$ planes specified by
$(\mathcal L,A)$, its family of extensions to a tested rank $m'>m$
is the relative Grassmannian of rank-$(m'-m)$ subbundles of
$\OO^{\oplus r}/A$. These extension spaces are smooth over their
base even when the base is singular. All the singularities of this
part of the flag diagram come from $Z$.

\subsection{Fixed multidegrees}

We can impose several equations on the ambient space. Let the
multidegree be fixed while $r$ grows. The advantage of the
coefficient system \eqref{eq:linear} is that every further equation
in it vanishes on each of the prescribed plane families, including
over the nonreduced base.

\begin{theorem}\label{thm:ci}
Let $d_1,\ldots,d_l\ge3$ be a fixed list and put $d=\max_j d_j$.
Over an infinite field each projective scheme $Z$ occurs as the
entire scheme of rank-$r$ planes on a smooth Fano complete intersection
of this multidegree for every sufficiently large $r$. The simultaneous
isomorphisms \eqref{eq:scheme} hold in the range \eqref{eq:range}
with this value of $d$ and suitable constants.
\end{theorem}
\begin{proof}
Use the embedded $Z$ of Section~\ref{sec:ruling}. For each $j$
choose an independent equation $f_j$ in the system
\eqref{eq:linear} of degree $d_j$. Require that an equation of
degree $d$ satisfy Proposition~\ref{prop:avoid}. This is a nonempty
open condition on its coefficient tuple after excluding the bad
closures. For all ranks under consideration the plane scheme of
this one equation equals the prescribed family. Every other
equation vanishes on the same family, so the plane scheme of the
common zero locus equals that family. This is equality of schemes
since the ideal of the intersection of the plane schemes is the sum
of their ideals.

Write $N_0=nr$ and work over an algebraic closure. At a point off
$Z\times\PP^{r-1}$, all first jets of all $l$ equations can be
chosen independently, as in Section~\ref{sec:avoid}. A common zero
with dependent differentials gives a nonzero relation among these
differentials up to scalar. For a fixed point and fixed relation
the $l$ values and the $N_0-1$ coordinates of the relation are
independent conditions, using local trivializations of the line
bundles. The point and relation vary in dimension
$(N_0-1)+(l-1)$, one less than the number of conditions.

At a point on the base locus all equations already vanish.
For each linear relation with a nonzero coefficient, varying the
corresponding equation allows its differential to run through at
least the conormal space of the Segre variety. Thus the relation
imposes at least $(n-1)(r-1)$ independent conditions. The point and
the relation together cost at most $n+r-2+l-1$ parameters. This
is strictly smaller for all large $r$.

Consequently a nonempty open in the product of coefficient spaces
gives full Jacobian rank at every common zero. The height theorem
ensures nonemptiness of the intersection for $N_0>l$. It is then a
smooth complete intersection of dimension $N_0-1-l$. For $N_0-1\ge
2l$, any two geometric components of this dimension must meet by the
projective dimension theorem. Smoothness therefore implies geometric
integrality. Finally the canonical bundle is
$\OO(\sum_j d_j-N_0)$ by adjunction. Intersect the opens for smoothness
and for the largest degree and choose a ground-field tuple.
\end{proof}

\subsection{Sharpness at degree two}

For context the exclusion of quadrics from the fixed-degree
universality theorem is necessary. We include an argument valid in
characteristic two.

\begin{proposition}
For a smooth quadric hypersurface $Y$ over a field, every
$F_{m-1}(Y)$ is smooth over that field.
\end{proposition}
\begin{proof}
Work over an algebraic closure at an isotropic subspace $A$, where
the defining quadratic form $q$ vanishes identically. Its polar form
$B$ satisfies $B(A,A)=0$. The induced map from the ambient space
to $A^\vee$ is surjective. Otherwise some nonzero vector in $A$
would pair to zero with every vector, giving a singular point of
$Y$. The map factors through the quotient by $A$.

A tangent vector to the Grassmannian at $A$ is a linear map $T$
from $A$ to that quotient. The differential of the section defining
the plane scheme sends it to $v\mapsto B(v,Tv)$. Every quadratic
form on $A$ is the diagonal of a bilinear form, by choosing an
ordered expression for its monomials. By the surjectivity just
proved, any such bilinear form can be written $(v,w)\mapsto B(v,Tw)$.
Thus the differential surjects onto all quadratic forms, proving
smoothness by the Jacobian criterion.
\end{proof}

\section{Consequences and questions}

In the construction of Corollary~\ref{cor:near} every geometric
rank-$r$ plane contains the same nonzero space $C$. If $Z$ is
nonempty these planes have maximal dimension, since a larger space
would have a rank-$r$ subspace missing a vector of $C$.

For the embedding of $Z$ used in this construction the tautological
bundle is $\OO_Z^{\oplus s}\oplus\OO_Z(-1)^{\oplus t}$, and the
Pl\"ucker bundle is $\OO_Z(t)$. The integer $t$ stays fixed while
$r$ grows. This provides a second contrast with the family of
Theorem~\ref{thm:infinite}, where the Pl\"ucker power grows with $r$.
In the second construction the common subspace is
recovered as a constraint on every plane without being imposed in
the definition of the parameter scheme.

Over a finite field $\FF_q$ Corollary~\ref{cor:near} gives equality of counts
\[
             |F_{r-1}(X)(\FF_{q^a})|=|Z(\FF_{q^a})|
                        \qquad(a\ge1).
\]
The scheme identification retains strictly more information than
these counts, as the double point in Section~7 illustrates. These
counts concern the plane scheme. No equality of zeta functions of
the ambient hypersurfaces is required.

The following questions remain. Can smooth cubics over every odd finite
field realize all projective schemes in this way? Over characteristic zero, how small an additive
constant in $2r+b_0$ can suffice for a given $Z$? For a nonempty
scheme which is not finite \'etale, Lemma~\ref{lem:half} gives
$b_0\ge1$.
Finally, for the particular ruling \eqref{eq:ruling}, what is the
optimal constant in the range $r-m\le c m^{d-2}$? The obstruction
of Proposition~\ref{prop:obstruction} applies to all hypersurfaces
containing the ruling, regardless of how their equations are found.

\end{document}